\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{microtype}

\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Improved Turán bounds for hypercubes in every dimension at least four},pdfauthor={Bernardo Quintero}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\ex}{ex}
\title{\bfseries Improved Tur\'an bounds for hypercubes\\in every dimension at least four}
\author{Bernardo Quintero}
\date{23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We improve the Janzer--Sudakov upper bound on the Tur\'an number of the hypercube $Q_d$ for every fixed $d\ge4$. For large $d$, the saving from the quadratic exponent is
$1/d+4/(3d^2)+O(d^{-3})$, increasing the second-order coefficient from $1$ to $4/3$. The saving exceeds $1/(d-1)$ from dimension nine onwards. We first count homomorphisms in which each parity class contains a distance-two pair with few common neighbours in the host. For the stronger estimate in dimensions at least eight, we keep one coordinate fixed during a sequence of reflections. This gives a recursion on bipartite graphs whose two parts can differ in size and degree.
\end{abstract}

\section{Introduction}
A dense graph contains many homomorphic images of a hypercube, yet these images can collapse an entire parity class to a single vertex. Separating genuine copies from this concentration is the central difficulty in bounding the hypercube Tur\'an number. We give two ways to retain useful information during the reflections that propagate such a collision. One works in every fixed dimension at least four. The other can be iterated and improves the second-order term as the dimension grows.

Throughout, graphs are finite and simple and have order $n\ge2$. The graph $Q_d$ has vertex set $\{0,1\}^d$, with edges between strings differing in one coordinate. Its two parity classes consist of strings of even and odd weight. The number $\ex(n,Q_d)$ is the maximum number of edges in an arbitrary $n$-vertex graph with no subgraph isomorphic to $Q_d$. All copies are ordinary subgraphs, with no induced condition. The dimension $d$ is fixed when $n$ tends to infinity. All implicit constants may depend on $d$ only. Homomorphisms are labelled and may identify vertices. Addition of binary strings is modulo two, and $e_j$ is the $j$th unit vector.

Write
\[
 m=2^{d-1},\qquad t=2^{d-2},\qquad
 D=(d-1)m,\qquad a=\frac{m-1}{D}.
\]
Janzer and Sudakov~\cite[Theorem 1.4]{JS} proved $\ex(n,Q_d)=O_d(n^{2-a})$ for $d\ge3$. Our first bound gives a positive further saving in every dimension under consideration.

\begin{theorem}\label{thm:spread}
For every fixed integer $d\ge4$,
\[
 \ex(n,Q_d)=O_d(n^{2-a-\varepsilon_d}),
\]
where $\varepsilon_4=119/82944$ and, for $d\ge5$,
\begin{equation}\label{eq:epsilon}
 \varepsilon_d=\frac{da-1-(d-2)a^2}{D-d+2}.
\end{equation}
In particular, $\varepsilon_d>0$ and
$\varepsilon_d\sim 1/(d^3 2^{d-1})$ as $d\to\infty$.
\end{theorem}

For dimensions at least eight a recursive use of a smaller host graph gives the following stronger estimate.

\begin{theorem}\label{thm:recursive}
For every fixed integer $d\ge8$,
\[
 \ex(n,Q_d)=O_d(n^{2-b_d}),
\]
where
\begin{equation}\label{eq:bd}
 b_d=\frac{3d^2+4d-1}{d(3d^2+1)}
 -\frac{3d^3+3d^2-3d+1}{2^{d-2}d(d+1)(3d^2+1)}.
\end{equation}
For $d=8$ we have $b_8-a=4805/6225408>0$. For every $d\ge9$ we have $b_d>1/(d-1)$. Furthermore,
\[
 b_d=\frac1d+\frac{4}{3d^2}+O(d^{-3})
 \qquad(d\to\infty).
\]
\end{theorem}

The two theorems therefore improve the Janzer--Sudakov exponent for every fixed $d\ge4$. At $d=8$, direct substitution gives $b_8>a+\varepsilon_8$. For $d\ge9$, Theorem~\ref{thm:recursive} is stronger because $a+\varepsilon_d<1/(d-1)<b_d$. For $d=4,5,6,7$, respectively, Theorem~\ref{thm:spread} gives exponent savings beyond $a$ of
\[
 \frac{119}{82944},\qquad \frac{29}{249856},\qquad
 \frac{79}{998400},\qquad \frac{227}{6209536}.
\]
Although the recursive bound is stronger already at $d=8$, we still have $b_8<1/7$. The asymptotic expansion in Theorem~\ref{thm:recursive} concerns the explicit bound as $d$ grows, after the fixed-dimension extremal estimate. It makes no assertion uniform in $d$ and $n$.

The earlier general estimate $O_d(n^{2-1/d})$ follows from bounded-degree bipartite embedding results of F\"uredi~\cite{F} and Alon, Krivelevich and Sudakov~\cite{AKS}. Sudakov and Tomon~\cite{ST} improved it to $o(n^{2-1/d})$ for cubes. Janzer and Sudakov~\cite{JS} obtained the power saving $a$, using a reflection argument that propagates collisions through a parity class. The reflection-group approach to graph norms of Conlon and Lee~\cite{CL} provides related counting methods. Baek, Conlon and Lee~\cite{BCL} extend the Janzer--Sudakov bound to generalised incidence graphs, recovering the same exponent for hypercubes. We use the reflection and percolation framework of~\cite{JS}, and give the needed arguments explicitly.

The classical estimate $\ex(n,Q_3)=O(n^{8/5})$ is due to Erd\H{o}s and Simonovits~\cite{ES}. The three-dimensional problem is outside our range. Erd\H{o}s asked about the cube in~\cite[p.~35]{E64}. The order of growth in problem~576~\cite{EP} remains open.

The first proof counts maps in which both parity classes spread, meaning that each contains a distance-two pair whose images have small codegree. Two coordinates remain fixed during a sequence of reflections. This permits a change of root in the final exploration and charges the collision to one codegree moment. The four-cycle excess in the lower count pays for this moment. Dimension four needs a separate argument using antipodal pairs and partial boxes.

The recursive proof instead singles out one coordinate. Every diagonal using that coordinate must have small codegree. These restrictions survive reflections in the other coordinates. A collision can fill one parity in one layer, while the other layer maps into a smaller bipartite graph. Its new size and degree bounds permit the same argument to be repeated. A discounted merge of two decreasing sequences solves the resulting recursion.

Sections~\ref{Ssec2}--\ref{Ssec5} prove Theorem~\ref{thm:spread}, from local exploration through the codegree moment. Sections~\ref{Rsec2}--\ref{Rsec4} develop the oriented counts and smaller-host recursion. Sections~\ref{Rsec5} and~\ref{Rsec6} solve it and prove Theorem~\ref{thm:recursive}.
\section{Exploring a small set}\label{Ssec2}

Throughout Sections~\ref{Ssec2} and~\ref{Ssec3} let \(G\) be a bipartite \(Q_d\)-free graph
of order \(n\) and maximum degree at most \(\Delta\), where
\(\Delta\ge1\). We write \(\lesssim\) for a bound up to a constant
depending only on \(d\). For a set \(U\) of host vertices write
\(r_y=|N(y)\cap U|\). We want to choose a neighbour \(y\) of a known
vertex and then up to \(d-1\) neighbours of \(y\) in \(U\).

\begin{lemma}\label{lem:local} For every \(U\) and every host vertex \(u\),
\begin{equation}
       \sum_{y\in N(u)}(1+r_y)^{d-1}
                   \lesssim \Delta+|U|^d .                            \label{S2}
\end{equation}
\end{lemma}

\begin{proof} Call a \(d\)-set poor if it has fewer than \(m\) common neighbours.
Every \(m\)-set contains a poor \(d\)-set. Indeed, otherwise map one
parity of \(Q_d\) bijectively onto this \(m\)-set and choose distinct
images of the opposite positions greedily. Any two elements of this $m$-set lie in a common $d$-subset. Since that subset has a common neighbour, both elements lie in the same host part. Thus the entire $m$-set lies in one part, and every candidate image on the opposite parity lies in the other part. This would give a copy.

If \(r_y\ge m\), at least
\(\binom{r_y}{m}/\binom{r_y-d}{m-d}=\binom{r_y}{d}/\binom{m}{d}\)
poor \(d\)-sets lie in \(N(y)\cap U\), by covering its \(m\)-sets.
Each such \(d\)-set is counted fewer than \(m\) times over all \(y\).
Thus \(\sum_{y:r_y\ge m} r_y^d\lesssim |U|^d\). The remaining
neighbours of \(u\) contribute \(O_d(\Delta)\) to \eqref{S2}. \end{proof}

In particular if \(|U|^d\lesssim\Delta\), the whole choice described
above costs \(O_d(\Delta)\), even when some of the neighbours in \(U\)
have already been prescribed. We may choose \(U\) afresh from the
previously revealed values at each step.

Here is a second consequence. Let \(c(u,v)=|N(u)\cap N(v)|\). Suppose
\(0<r\le1\) varies with the host, with \(\Delta r^d\to\infty\).
Then uniformly in \(u\),
\begin{equation}
                |\{v:c(u,v)\ge r\Delta\}|\lesssim 1/r .               \label{S3}
\end{equation}
Indeed, choose \(U\) of size \(h=\lfloor\Delta^{1/d}\rfloor\)
from this set if possible. Then
\(h r\Delta\le\sum_{y\in N(u)}r_y\lesssim\Delta\) by \eqref{S2}, impossible
eventually. Thus the whole set has size at most \(h\) and we may
apply the same argument to it.

\section{A bound on spread maps}\label{Ssec3}

Let \(S\) be any symmetric reflexive relation on the host, with
maximum row size \(s\) satisfying \(s^d\le\Delta\). Call its pairs
close and the other pairs far. We do not require transitivity.
Write $S(u)=\{v:(u,v)\in S\}$. A set of positions in one parity \emph{spreads} under a map if some two
positions in it at Hamming distance two have far images.

Let \(M\) count homomorphisms \(Q_d\to G\) for which both parities
spread. Write \(X,Y\) for the two parities in either order.

\begin{proposition}\label{prop:spread} Suppose \(1/\Delta\le r\le1\) and
\(c(u,v)\le r\Delta\) for every far pair. Then
\begin{equation}
       M\lesssim B,\qquad
       B=n\Delta^m(r^2+\Delta^{-1/2})+
            \Delta^{m-d}\sum_{u,v\ \mathrm{far}}c(u,v)^d .              \label{S4}
\end{equation}
The sum is over ordered pairs of host vertices.\end{proposition}
\begin{proof}
We first force a half in which one parity does not spread. We then count these maps by exploring from a suitable position.

\subsection{Forcing a half that does not spread}\label{Ssec3.1}

A reflection interchanges two coordinates, possibly complementing both
as it does so. It fixes a set \(F\) and exchanges two open quarters
\(A,A'\). For an ordinary interchange the two quarters have patterns
\(10,01\), and for the complemented one they have patterns \(00,11\).
There are no edges between the quarters. We call \(F\cup A\) and
\(F\cup A'\) the two halves. Write \(\phi\) for the reflection.
For a set of marked positions \(R\) define
\[
         R_A=(R\cap F)\cup(R\cap A)\cup\phi(R\cap A)
\]
and similarly for \(R_{A'}\). A map counted in \(M\) is deficient if
one parity fails to spread in some half of some ordinary or complemented reflection. Let \(\mathcal P\) count these maps.

We first show \(M\lesssim \mathcal P\). We give the details because we will
need the same comparison with more constraints. If \(M>0\), some
fixed pair of positions of the same parity has equal images in at least
a constant fraction of \(M\), since \(G\) contains no \(Q_d\).
Let \(M_R\) count maps in \(M\) constant on \(R\), initially that pair.
When both \(R_A,R_{A'}\) are nonempty we have
\begin{equation}
               M_R\le \mathcal P+(M_{R_A}M_{R_{A'}})^{1/2}.                    \label{S5}
\end{equation}

Indeed, outside the exceptional term we may require both parities to
spread in each of the two halves of the current reflection. Fix the
map on \(F\) and the common image on \(R\). The two numbers of
extensions multiply. Summing and applying Cauchy--Schwarz gives two
sums of squares. Each counts maps formed from two independent
extensions of the same half, reflecting the second onto the other
quarter. The spread witnesses survive there, and the common image
is determined by the resulting map since each new marked set is
nonempty. This proves \eqref{S5}.

We recall the percolation argument of
Janzer and Sudakov~\cite[Lemmas 2.11 and 2.18]{JS}.
Translate the initial pair by bitwise addition and permute coordinates
so that one position is zero and the other has ones in at least the first
two places. Relabelling conjugates allowed reflections to allowed
reflections. Duplicate \(00\) across the complemented interchange of
these bits. This produces \(\{0,e_1+e_2\}\), with the other outcome
also nonempty. From the even positions on the first \(k\) bits
duplicate \(10\) under the ordinary interchange of \(k,k+1\), then
\(00\) under the complemented one. This produces first the patterns
\(00,10,01\), then also \(11\), giving all even positions on the first
\(k+1\) bits. Both operations retain a marked fixed position.
The full parity cannot spread if constant.

Here and below we use the following consequence of \eqref{S5}. Along a chain
of at most \(O_d(1)\) steps suppose
\[
    K_0\gtrsim M,\quad K_i\le E+\sqrt{M K_{i+1}},\quad
    K_{\rm last}\lesssim E .
\]
Then \(M\lesssim E\). Indeed if \(K_i\ge cM\), either
\(E\ge cM/2\) or \(K_{i+1}\ge c^2M/4\).

Applying this with \(K_i=M_{R_i}\), \(E=\mathcal P\) and the unchosen
outcome bounded by \(M\) gives the claim.

\subsection{A choice between local exploration and a distant position}\label{Ssec3.2}

Fix a deficient half and parity accounting for a constant fraction of
\(M\). Let \(H\) be the positions of this parity \(X\) in the half.
Every two positions in \(H\) at distance two have close images. First
consider the case in which each position of \(X\setminus H\) has
image close to some image on \(H\). Here and below $f$ denotes the homomorphism being counted. We claim this costs at most
\begin{equation}
                         O_d(n\Delta^m r^2).                           \label{S6}
\end{equation}

Translate and relabel the two bits, allowing the parity names to interchange, so that the omitted quarter is \(00\).
The positions of \(Y\) in the opposite quarter \(11\) have all their
neighbours in \(H\), and together they cover \(H\). Their incidence
graph with \(H\) is a \(Q_{d-2}\) with two additional leaves at each
\(Y\)-position in that subcube, hence connected. Fix a first image on
\(H\) in \(n\) ways. Visit these \(Y\)-positions in connected order,
each time from an already assigned neighbour with image \(u\). Every
new \(X\)-image at that step belongs to \(S(u)\). By \eqref{S2} the cost per
\(Y\)-position, including all its new neighbours, is \(O_d(\Delta)\).

Now fix a witnessing pair for spread on \(X\). Its two common
\(Y\)-neighbours are outside \(11\), since the pair is not contained
in \(H\). Reserve both for last. Every other \(Y\)-position has an
already assigned neighbour in \(H\). All new images in \(X\) lie in
\(\bigcup_{h\in H} S(f(h))\), a set of size \(O_d(s)\) known after
the first stage. Thus \eqref{S2} again costs \(O_d(\Delta)\) per step.

All positions in \(X\) are covered because each has \(d>2\) neighbours.
The two reserved images have at most \(r\Delta\) choices each, proving
\eqref{S6} after summing over the bounded number of witnessing pairs.

It remains to handle the case in which some \(z\in X\setminus H\)
has image far from every image on \(H\). If \eqref{S6} does not already
give \(M\lesssim B\), we can fix such a \(z\) accounting for a constant
fraction of \(M\). Translate \(z\) to zero, with \(X\) now even, and
put the defining bits first. Thus \(H=\{x\in X:x_1=1\text{ or }x_2=1\}\).

\subsection{Keeping two coordinates unchanged}\label{Ssec3.3}

For \(2\le i\le d-1\) put
\[
           R_i=\{x\in X:x_j=1\text{ for some }1\le j\le i\}.
\]
Here \(R_2=H\) and \(R_{d-1}=X\setminus\{0\}\) by parity. Let \(K_i\)
count maps in \(M\) satisfying the following two conditions.

\begin{itemize}
\item The image of zero is far from every image on \(R_i\).
\item For every distance-two pair in \(R_i\) whose two differing coordinates
  include \emph{2 or \(d\)}, the images are close.
\end{itemize}

We have \(K_2\gtrsim M\) in the case under consideration. The choice
of the two coordinates will let us count \(K_{d-1}\) from several
possible starting positions.

For $2\le i\le d-2$, interchange bits \(1,i+1\), taking \(10\) as the quarter
to duplicate. The origin is fixed. The resulting marked set is
\(R_{i+1}\), since the omitted set, formerly specified by \(i\)
initial zeros, now requires \(i+1\) initial zeros.
Neither bit 2 nor bit \(d\) moves.

No pair in the second condition can straddle the open quarters, since
a distance-two pair straddling them differs precisely in bits \(1,i+1\).
Consequently the conditions factor over the halves once the map on
the fixed set is given. They persist in the enlarged set upon
duplication. Both halves already spread on \(X\), witnessed by
\(0,e_2+e_d\) in the fixed set.

We claim
\begin{equation}
                K_i\lesssim n\Delta^{m-1/2}
                                      +\sqrt{M K_{i+1}} .               \label{S7}
\end{equation}
In fact the square-root term has coefficient one. If \(Y\) spreads in
both halves, apply Cauchy--Schwarz as in \eqref{S5}, retaining only membership
in \(M\) for the other outcome.

Otherwise \(3m/4\) positions in \(Y\) have close images along a
connected graph of distance-two pairs, by the same description of a
half as in Section~\ref{Ssec3.2}. We also have this assertion for \(H\) on \(X\)
using just pairs differing on bit \(d\). Indeed, delete bit \(d\)
from each even word in \(H\). The remaining masks have at least one
of bits 1 and 2 present and form a connected graph under single-bit
changes. Lifting those changes gives the claimed pairs.

There is a cube edge joining these two sets, since each contains more
than half its parity and the cube has a perfect matching. Choose its
images in at most \(n\Delta\) ways. Extend along the two connected
graphs of close pairs, with at most \(s\) choices at each new position,
and then along ordinary cube edges for the remaining positions.
The resulting bound, up to a constant, is
\[
        n\Delta\,s^{3m/2-2}\Delta^{m/2}
        \le n\Delta^{1+m/2+(3m/2-2)/d}
        \le n\Delta^{m-1/2},
\]
since $(d-3)(m-3)\ge5$, with equality when $d=4$. This proves \eqref{S7}.

\subsection{All but one position}\label{Ssec3.4}

To count \(K_{d-1}\), remove \(0\) and its \(d\) neighbours.
For each \(j\in[d]\), choose
\[
       \ell_j\in\{2,d\}\setminus\{j\},\qquad
       k_j\notin\{j,\ell_j\},\qquad u_j=e_j+e_{k_j}.
\]
When we restore the removed positions with \(f(0)=v\), the number
of possibilities for the neighbours of zero is at most
\begin{equation}
     \prod_{j=1}^d c(v,f(u_j))
            \le \frac1d\sum_{j=1}^d c(v,f(u_j))^d ,                    \label{S8}
\end{equation}
because \(u_j\) is adjacent to \(e_j\). In each summand we keep the
condition that \(v\) is far from \(f(u_j)\).

For a fixed summand, write \(\ell=\ell_j\). We claim that after
prescribing \(f(u_j)\) the number of admissible maps of the remaining
graph is \(O_d(\Delta^{m-d})\). This is why we kept two coordinates
unchanged. For every \(j\) we can omit one of them, different from
\(j\), in the following description.

Represent an even position by the set of its ones outside coordinate
\(\ell\). That coordinate is then determined. The remaining even
positions are the nonempty masks. Each remaining odd position \(y\)
has weight at least three. Pair it with the even position \(x=y+e_\ell\).
The masks of these paired \(x\)'s are exactly those of size at least
two. All other neighbours of \(y\) are obtained from \(x\) by changing
\(\ell\) and one further coordinate, hence have images close to
\(f(x)\). In terms of masks these are precisely single-bit changes.

The mask of \(u_j\) has size two. Starting there, visit all masks
of size at least two in connected order, possible since each has a
path of additions to the full mask. Before a mask is processed its image \(f(x)\) is known. At that step
choose its paired \(y\)-image and the new neighbours in
\(S(f(x))\). This reveals every adjacent mask, maintaining the invariant.
By \eqref{S2} this costs \(O_d(\Delta)\). This process also
covers every singleton mask, since it is a neighbour of a size-two
mask. There were \(m-d\) steps, proving the claim.

Summing each term of \eqref{S8} over the image of the starting position $u_j$ and the exceptional image $v$ gives
\[
              K_{d-1}\lesssim\Delta^{m-d}
                             \sum_{u,v\ \mathrm{far}}c(u,v)^d\le B.
\]
Now apply the comparison following \eqref{S5} to \eqref{S7} with \(E\) a constant
times \(B\). This proves Proposition~\ref{prop:spread}. \end{proof}

\section{Forcing spread maps}\label{Ssec4}

Let \(b=a+\varepsilon_d\) and \(\tau=(1-b)/d\).
The parameter checks in Section~\ref{Ssec5} give
\[
               a<b<1/(d-1),\qquad
               0<\tau<\beta_0=b(1-b).
\]
Suppose the asserted bound fails. We use a sequence of bipartite
graphs of order \(n\), without \(Q_d\), such that, writing
\(p=2e(G)/n^2\) and \(L=pn^b\), we have
\begin{equation}
          L\to\infty,\qquad \Delta(G)\le\Delta=Knp,\qquad
          e(G[W])\le K L |W|^{2-b}                                  \label{S9}
\end{equation}
for every subset \(W\) and a constant \(K\) depending only on \(d\).
We use a maximum-degree reduction in the spirit of the almost-regular subgraph theorem of Erd\H{o}s and Simonovits~\cite[Theorem~1]{ES}. We prove the precise form needed here. Pass to bipartite subgraphs retaining at least half the edges.
In each, maximise \(e(J)/|V(J)|^{2-b}\) over nonempty induced subgraphs \(J\). The orders of the maximisers tend to infinity,
since the ratios are bounded on every bounded range of orders. In a maximising subgraph of order \(N\)
and size \(E\), all edges incident to \(1\le k\le N/2\) specified vertices
number at most
\[
                  (N/k) E(2k/N)^{2-b}.
\]
Indeed, add \(k\) uniformly chosen outside vertices to the specified set.
Apply the maximality bound to this sample, and use inclusion probability
at least \(k/N\) for each incident edge. Remove vertices of degree
greater than \(C E/N\). There are at most \(2N/C\) of them and their
edges cost at most half for a sufficiently large uniform \(C\).
Keep the removed vertices as isolated vertices. The maximum original
ratio is comparable to \(L\), so all three assertions of \eqref{S9} follow.

Apply Proposition~\ref{prop:spread} with \(r=n^{-\tau}\). Declare vertices close
if equal or of codegree at least \(r\Delta\). Since
\(\Delta r^d=K L\to\infty\), \eqref{S3} gives \(s\lesssim n^\tau\),
so \(s^d\le\Delta\) eventually. We will use
\[
        H_j=|\operatorname{Hom}(Q_j,G)|,\qquad
        Z=\frac{H_2}{n^4p^4}\ge1 .
\]
Join two maps of \(Q_j\) if their corresponding images are adjacent
at every position. The new graph has \(H_j\) vertices, \(H_{j+1}\)
ordered edges and \(H_{j+2}\) homomorphisms of a four-cycle.
The four-cycle inequality, by Cauchy--Schwarz twice, gives
\(H_{j+2}\ge H_{j+1}^4/H_j^4\). Equivalently \(2^{-j}\log H_j\)
is convex as a sequence in \(j\).
Here \(H_0=n,\ H_1=n^2p\), giving \(Z\ge1\) and, by extrapolation,
\begin{equation}
       H_j\ge n^{2^j}p^{j2^{j-1}},\qquad
       (H_{d-1}/H_{d-2})^4\ge n^{2m}p^{dm} Z^{(d-1)m/2}.             \label{S10}
\end{equation}
For the second inequality extrapolate the line through \(d-2,d-1\)
to \(d\) in the convex sequence. Its extrapolated value is at least
that of the line through \(1,2\). The factor involving \(Z\) retains
any excess in the four-cycle count.

Almost all \(Q_{d-1}\)-maps spread on both parities. Indeed, if one
parity fails to spread, expose its first image and then visit the
opposite positions in an order connected in their distance-two graph, starting at a neighbour of the first assigned position. Each step chooses one new
image and up to \(d-2\) neighbours close to an already known neighbour,
at cost \(O_d(\Delta)\) by \eqref{S2}. Thus there are \(O_d(n\Delta^t)\)
such maps, where \(t=m/2\) as above. By \eqref{S10} this is \(o(H_{d-1})\), since
\[
       t-1-(d-2)tb>0.
\]
Here \(t\ge d-1\) and \(b<1/(d-1)\).

In the auxiliary graph on \(Q_{d-2}\)-maps keep only the edges which
give \(Q_{d-1}\)-maps spreading on both parities. This is symmetric
under interchanging the two layers. There remain
\((1-o(1))H_{d-1}\) ordered edges. Each four-cycle homomorphism in
this graph gives a labelled \(Q_d=Q_{d-2}\square C_4\) map, which
spreads on both parities already on two adjacent layers. By \eqref{S10},
\begin{equation}
 M\ge(1-o(1))(H_{d-1}/H_{d-2})^4,\qquad
 \frac M{n\Delta^m}\gtrsim L^D n^{-D\varepsilon_d} Z^{D/2}.           \label{S11}
\end{equation}

\section{Paying for the exceptional position}\label{Ssec5}

Write \(\varepsilon=\varepsilon_d\) and \(\gamma=d-1/b\).
We prove
\begin{equation}
           \sum_{x,z\ \mathrm{far}} c(x,z)^d
              \lesssim n\Delta^d L^d Z n^{-D\varepsilon}.              \label{S12}
\end{equation}
Since \(D\varepsilon\le\gamma\tau<\tau\) by the checks below, \eqref{S4}
then implies \(M/(n\Delta^m)\lesssim L^d Z n^{-D\varepsilon}\).
This contradicts \eqref{S11}, as \(D>d,\ Z\ge1,\ L\to\infty\).

For the codegrees above a cutoff use the following local consequence
of the last bound in \eqref{S9}. Uniformly for \(0<u\le1\) and
\(u\ge u_0=L n^{-\beta_0}\),
\begin{equation}
           |\{z:c(x,z)\ge u\Delta\}|\lesssim(L/u)^{1/b}.               \label{S13}
\end{equation}
Indeed, take this set
as one part and \(N(x)\) padded with isolated vertices to
\(\lceil\Delta\rceil\) as the other.

If the set is nonempty the padded density is at least \(u/2\).
Sample the larger part down to the smaller, preserving at least that
density. The induced-subgraph estimate in \eqref{S9} is still valid on the
sample, even with the added isolated vertices. Thus the smaller size
is \(O_d((L/u)^{1/b})=O_d(n^{1-b})\). This cannot be the padded size
as \(L\to\infty\), proving \eqref{S13}.

For each fixed \(x\), split the range
\(u_0\Delta\le c(x,z)< r\Delta\) into dyadic intervals, truncating
the last one at its lower end. In the interval with upper end \(u\Delta\)
the number of \(z\)'s is \(O_d((L/u)^{1/b})\). Summing a geometric
series, the total cost on this range is
\[
         O_d(\Delta^d L^{1/b} r^\gamma)
                  \lesssim\Delta^d L^d n^{-D\varepsilon}.
\]
If \(u_0\ge r\) the range is empty.

\subsection{Smaller codegrees in dimensions at least five}\label{Ssec5.1}

Put \(\Phi(\xi)=d\xi-1-(d-2)\xi^2\). Using \(H_2=\sum_{x,z}c(x,z)^2\),
the smaller codegrees contribute at most
\[
        (u_0\Delta)^{d-2}H_2
           \lesssim n\Delta^d L^d Z\,n^{1-2b-(d-2)\beta_0}
           = n\Delta^d L^d Z\,n^{-\Phi(b)}.
\]
This suffices since \(\Phi(b)\ge D\varepsilon\).

\subsection{Smaller codegrees in dimension four}\label{Ssec5.2}

Here the numerical test with \(\Phi(b)\) fails. Instead we use the
antipodes of the four-cube.

On one parity class of \(Q_4\) the eight vertices form four antipodal
pairs. Each vertex of the other class has a neighbourhood selecting exactly
one element of every pair. Indeed an odd distance to one end of an antipodal
pair is one or three, and the two distances sum to four. The eight
neighbourhoods are distinct since two different vertices of the same parity
have at most two common neighbours. In particular any two of the eight
required transversals differ in at least two coordinates.

Use the following box inequality. If an ordered relation \(W\subseteq U^4\)
has density \(\mu\), at least \(\mu^{16}|U|^8\) ordered choices of
\(u_{i,0},u_{i,1}\) for \(1\le i\le4\) have all sixteen transversals in
\(W\). To see this, duplicate the four coordinates successively, using
Cauchy--Schwarz on the variables outside the coordinate being duplicated.
At each step the normalised count is at least the square of the preceding one.

Call a tuple of four distinct vertices rich if it has at least eight
common neighbours. In \emph{every} set of \(h\) vertices of \(G\), the number
of ordered rich tuples is at most \(28^{1/16} h^{4-1/16}\).
Indeed a box of rich tuples on eight distinct vertices gives a \(Q_4\). Use the four pairs for the antipodes, and assign distinct witnesses to
the eight required neighbourhoods greedily. All corners in such a box
are in the same bipartition class, since each transversal has a common
neighbour and transversals differing in one coordinate intersect. The
witnesses are in the other class. Thus only choices repeating a vertex
are possible, at most \(28h^7\), which proves the bound.

Fix \(x\), and pad \(N(x)\) with dummy positions to a set \(U\) of
size \(N_0=\lceil\Delta\rceil\). For each \(z\) with \(c(x,z)<u_0\Delta\) and
\(c(x,z)\) larger than an absolute constant, apply the preceding bound
\emph{inside \(N(x)\cap N(z)\)}. At least half of \(c(x,z)^4\) ordered tuples
are distinct-entry tuples that are not rich. Let \(W\subseteq U^4\) be
the union of these sets of tuples, colouring each tuple by one arbitrary
witnessing \(z\). Every tuple occurs for at most seven witnesses.

Write \(\mu=|W|/N_0^4\). For \(I\subseteq[4]\) let \(P_I\) be the
probability that all corners of a random partial box belong to \(W\).
Choose two independent values for each coordinate in \(I\) and one
for each of the others, all uniform and independent on \(U\). Write
\(P=P_{[4]}\). The same duplication argument gives
\(P_{I\cup\{i\}}\ge P_I^2\) for \(i\notin I\), so
\begin{equation}
                     \mu^{16}\le P,\qquad
                     P_I\le P^{1/2^{4-|I|}}.                           \label{S14}
\end{equation}

A full box in \(W\) with eight distinct vertices and distinct colours
on the eight required transversals gives \(Q_4\).
Repetition of a vertex across different coordinates is impossible
since each transversal has distinct entries. Equality within a pair
of one coordinate contributes at most \(N_0^{-1}P^{1/2}\) to \(P\),
by forgetting one copy and using \eqref{S14}.

Consider two different required transversals with the same colour.
Choose two coordinates on which they differ. First sample everything
except the second transversal's values at those two coordinates.
The face fixing the selected coordinates to the first transversal's values and varying the other two coordinates must lie in $W$, an event of probability
at most \(P^{1/4}\). This already fixes the first transversal and its
colour \(z\). Both fresh values must belong to \(N(x)\cap N(z)\),
of size less than \(u_0\Delta\). We bound the joint event that the full box lies in $W$ and this pair has equal colours. Thus
\begin{equation}
             P\le 4N_0^{-1}P^{1/2}
                   +28 u_0^2P^{1/4}.                          \label{S15}
\end{equation}
If \(P>0\), the larger term on the right gives either
\(P\lesssim N_0^{-2}\) or \(P\lesssim u_0^{8/3}\). Thus \eqref{S14} gives
\[
             \mu\lesssim N_0^{-1/8}+u_0^{1/6}.
\]
Since \(b/6<1/8,\ N_0\ge n^{1-b}\) for large \(n\), and
\(4(1-b)-\beta_0/6>1\), we have \(\mu\lesssim L^{1/6}n^{-\beta_0/6}\) and
\[
      \sum_{z:\ c(x,z)<u_0\Delta}c(x,z)^4
       \le 14|W|+O(n)\lesssim\Delta^4 L^{1/6}n^{-\beta_0/6}.
\]
The additive term covers codegrees below the absolute cutoff.
Since \(\beta_0/6\ge D\varepsilon\), summing over $x$ bounds the small-codegree contribution in \eqref{S12}, using $L^{1/6}\le L^4$ and $Z\ge1$. The dyadic estimate bounds the rest.

\subsection{Checking the parameters}\label{Ssec5.3}

In dimension four \(D=24,\ D\varepsilon=a(1-a)/6\) and
\(a<b<1/3\), so \(D\varepsilon\le\beta_0/6\).
For \(d\ge5\), the numerator in \eqref{eq:epsilon} satisfies
\[
        (d-1)^2 \Phi(a)=1-\frac{d^2-3d+4}{m}-\frac{d-2}{m^2}.
\]
The right side equals \(29/256\) when \(d=5\), and both subtracted
terms decrease thereafter. Thus, as \((d-2)/D<1/16\),
\[
            0<D\varepsilon<16/(15(d-1)^2)<1 .
\]
In particular \(a<b<1/(d-1)\). Throughout this interval
\(\Phi'(\xi)=d-2(d-2)\xi>d-2\), so
\(\Phi(b)\ge \Phi(a)+(d-2)\varepsilon=D\varepsilon\).

Finally, in all dimensions under consideration,
\(a>1/d\), so \(0<\tau<\beta_0\), and
\[
        1>\gamma>d-1/a=\frac{m-d}{m-1}\ge\frac47,\qquad
        \gamma\tau>\frac{4(d-2)}{7d(d-1)}\ge D\varepsilon .
\]
For the last comparison use the value in dimension four and the bound
\(16/(15(d-1)^2)\) thereafter.
This completes the proof of Theorem~\ref{thm:spread}. The asymptotic follows from
\((d-1)^2 \Phi(a)\to1\) and \(D-d+2\sim d\,2^{d-1}\).
\section{Cubes, rectangles and reflections}\label{Rsec2}

The recursive argument assumes $d\ge8$. We keep $m=2t$ and introduce
\[
 \alpha=1-1/d,\qquad q=\alpha/2.
\]
The symbol $a$ remains the Janzer--Sudakov saving from the introduction. In the recursive argument $\Lambda$ is a fixed constant depending only on $d$, independent of the density amplification $L$ used earlier. Other auxiliary symbols are local to each proof. In particular, the close-pair relation is defined afresh in Section~\ref{Rsec3.1}.

\subsection{Counting consecutive dimensions}\label{Rsec2.1}

In a bipartite graph \(G\) with parts of sizes \(N_1,N_2\), let
\(B_j\) count \(Q_j\)-maps sending even strings to the first part and
odd strings to the second. For \(j\ge1\), flipping one bit shows that
the other orientation has the same count. Set \(B_0=\sqrt{N_1 N_2}\).
Suppose \(G\) has an edge.

Make an auxiliary bipartite graph on the two orientations of
\(Q_j\)-maps. Join maps that are adjacent at every position.
An ordered rectangle means a closed four-step walk starting in the first part, with repeated vertices allowed. The product of the part sizes is \(B_j^2\), also at \(j=0\).
There are \(B_{j+1}\) edges and \(B_{j+2}\) ordered rectangles,
allowing repeated vertices. Cauchy--Schwarz twice gives
\(B_{j+2}\ge B_{j+1}^4/B_j^4\). Thus \(2^{-j}\log B_j\) is
convex in \(j\). The last increment is at least the average increment from zero to $d-1$, giving
\begin{equation}
  (B_{d-1}/B_{d-2})^4
  \ \ge\ (B_{d-1}^{1/t})^{dm/(d-1)} (N_1 N_2)^{-m/(d-1)}.            \label{R1}
\end{equation}

For the total count \(H_j\) into any \(n\)-vertex graph, the same
argument uses all maps, with \(H_0=n\). Extending the first slope
gives, with \(p=2e(G)/n^2\),
\begin{equation}
                     H_j\ge(n^2p^j)^{2^{j-1}}.                      \label{R2}
\end{equation}

\subsection{Propagating a collision}\label{Rsec2.2}

We use the reflections and collision propagation proved in Section~\ref{Ssec3.1}. The same argument applies to any family whose defining constraints factor over the two halves after the images on the fixed set $F$ are fixed, and whose duplicated constraints remain in the family. Duplicating a half always uses two independently chosen extensions. It imposes reflected constraints on these extensions and does not require their image maps to be identical.

In a family preserved by the duplications used, if a fraction
\(\eta\) satisfies the current condition then at least a fraction
\(\eta^2\) satisfies the chosen child condition. Indeed use the
common image as a shared parameter. Both children have a mark,
so each map determines its parameter uniquely. The other child
costs at most the size of the family.

In particular if \(G\) is bipartite, \(Q_d\)-free and of maximum
degree at most \(\Delta\), then
\begin{equation}
                           H_d\lesssim n\Delta^m.                     \label{R3}
\end{equation}
Every map has a collision within one parity. Some such pair
accounts for a fraction bounded below in terms of \(d\). Propagating
its marks costs another such factor. Once that parity is constant
the count is at most \(n\Delta^m\).

\subsection{Keeping one coordinate}\label{Rsec2.3}

In \(Q_j\) distinguish a bit \(i\). Call a pair of positions a
diagonal if they differ in bit \(i\) and exactly one more bit.
Deleting \(i\) identifies each parity with \(Q_{j-1}\) and its
diagonals with the edges of that cube. In particular, no diagonal
crosses the open quarters of a reflection avoiding bit \(i\).
Duplicating either half carries each diagonal to a diagonal of the
same parity. Restrictions imposed on all these pairs therefore
factor and are preserved when the same test is used on each pair
of a parity.

We will also duplicate a test imposed on just one diagonal until
it is imposed on all diagonals of its parity. It suffices to
propagate one marked edge to all edges of \(Q_{j-1}\). Translate
the edge to \(\{0,e_1\}\). In turn use bit 1 and each other bit,
duplicating \(10\) under the ordinary reflection. This fills the
star at zero. Duplicating \(00\) under the complemented reflection
on bits 1 and 2 gives another full star at \(e_1+e_2\).
Now propagate these two centres as in Section~\ref{Rsec2.2}. A centre in the retained open quarter has its entire star in the retained half. At a fixed centre, an edge towards the discarded quarter pulls back to another edge at the same centre. The star at the reflected copy pulls back to the original star. Thus a full star at a retained centre and at its copy stays full. Stars centred at every vertex of one parity cover all edges, so all edges acquire
the test. Here an unmarked child is harmless, since there is
no shared image parameter.

\section{Clean maps in one lower dimension}\label{Rsec3}

\subsection{Few large codegrees}\label{Rsec3.1}

Let \(G\) be bipartite and \(Q_d\)-free. Use degree caps
\(D_1,D_2\ge1\) on the two parts. Given \(u\) in part \(i\) and
a subset \(U\) in that part put \(r_y=|N(y)\cap U|\). We have
\begin{equation}
                \sum_{y\in N(u)}(1+r_y)^{d-1}
                     \lesssim D_i+|U|^d .                            \label{R4}
\end{equation}

This is Lemma~\ref{lem:local} with the degree cap on the part containing $u$. Its proof uses the cap only through $|N(u)|\le D_i$, so the other part may have an independent cap.

Fix a sufficiently large constant $C=C(d)\ge1$. In part \(i\) call
two images close if they coincide or their codegree is at least
\begin{equation}
                            C D_i^\alpha.                                \label{R5}
\end{equation}
The set of images close to \(u\) has size at most \(1+D_i^{1/d}\).
Indeed, if there were at least $h=\lfloor D_i^{1/d}\rfloor$ distinct other images,
take these as \(U\) in \eqref{R4}. The sum is at least
\(h C D_i^\alpha\ge C D_i/2\), a contradiction for our choice of \(C\).

\subsection{A dichotomy}\label{Rsec3.2}

Call a map clean if neither parity has a diagonal with close images.
The distinguished bit is specified in each application. Either
\begin{equation}
                       B_{d-1}\lesssim
                         \max_{i=1,2} N_i D_i^t ,                    \label{R6}
\end{equation}
or at least half of the maps in the chosen orientation are clean.

Indeed, if at least half fail the test, one diagonal in one parity
has close images in a positive fraction depending only on \(d\).
Propagate this constraint by Section~\ref{Rsec2.3}. By Cauchy--Schwarz a
positive fraction still has every diagonal of that parity close.

Suppose this parity maps to part \(i\). Start with the image of
one of its positions, in at most \(N_i\) ways. From a known image
\(u\), expose the opposite position across the distinguished bit,
and then all of its neighbours still unknown. Their images lie
in the set \(U\) of images close to \(u\). By \eqref{R4} the entire
step costs \(O_d(D_i)\) since \(|U|^d\lesssim D_i\).
Process the starting parity in connected order on the projected $Q_{d-2}$. Each position is processed exactly once. At each step at most $d-2$ new neighbours are exposed, and all previously imposed adjacencies can only reduce the count.
Indeed each step reveals all projected neighbours, and the partners
across the distinguished bit form a perfect matching. An opposite position is revealed only at its own step, because all other vertices exposed belong to the starting parity. This proves
\eqref{R6}.

\section{The recursion}\label{Rsec4}

\subsection{From clean faces to one constant layer}\label{Rsec4.1}

Assume that the host has an edge and take the second alternative of Section~\ref{Rsec3.2}. In the auxiliary
bipartite graph on the two orientations of \(Q_{d-2}\)-maps keep
just the edges giving clean \(Q_{d-1}\)-maps. Use a distinguished
bit among the first \(d-2\) throughout. Every ordered rectangle
in the retained graph gives a clean \(Q_d\)-map. In fact each
diagonal lies in a face using at most one of the two new bits.
On a face with the reverse orientation, flip its free new coordinate. This preserves every distinguished diagonal and its images, so the same clean test applies.

Write \(M\) for the clean \(Q_d\)-count in the specified orientation.
The rectangle inequality and \eqref{R1} give
\begin{equation}
                 M\gtrsim (B_{d-1}/B_{d-2})^4
                \ge (B_{d-1}^{1/t})^{dm/(d-1)}
                              (N_1 N_2)^{-m/(d-1)}.                  \label{R7}
\end{equation}
For the first inequality the rectangle is ordered by its four
specified layers, so the resulting maps retain all their labels.

Some collision pair in one parity accounts for a positive fraction
of \(M\). We use only reflections avoiding the distinguished bit,
so cleanliness is preserved. If both marks are in the same layer
of that bit, Section~\ref{Rsec2.2} fills their parity within that layer.
If they are in different layers, select a remaining coordinate in
which they differ, and one other remaining coordinate. Use the
reflection making the first mark open, and duplicate its quarter.
If the second mark differs on just one of these bits, it is fixed.
If it differs on both, it is in the discarded quarter. Thus the
other child retains a mark. The chosen child now has two marks in
the same layer. Drop any additional marks and proceed as before.

Thus in a positive fraction of \(M\) one parity in one layer has
a single image \(u\), say in part \(i\). Fix that parity and layer.
Each position of the same parity in the other layer has a diagonal
to the constant layer.
Every position of this parity in the other layer must have an image
not close to \(u\). The opposite parity in that other layer maps
into \(N(u)\) because of the edges across the distinguished bit.

\subsection{The smaller rectangle}\label{Rsec4.2}

Let \(G_u\) be the bipartite graph induced between the vertices of
part \(i\) not close to \(u\) and the set \(N(u)\) in the other part.
Keep the original part numbering. This graph has the two bounds
\begin{equation}
 \begin{split}
   \text{maximum degree in part } i &\le C D_i^\alpha,\\
   \text{size of the opposite part} &\le D_i .                       \end{split} \label{R8}
\end{equation}
The other two bounds do not increase. Once we choose a map of the
uncollapsed layer into \(G_u\), the \(t\) remaining positions in
the collapsed layer have at most \(C D_i^\alpha\) choices each. Each
one must be adjacent to \(u\) and to its partner in the other layer.
We may drop all further cleanliness restrictions. Hence
\begin{equation}
                 M\lesssim N_i (C D_i^\alpha)^t
                            \max_u B_{d-1}(G_u).                    \label{R9}
\end{equation}

Each \(G_u\) is \(Q_d\)-free. We apply the dichotomy anew there,
computing codegrees in that graph. For the next application the
distinguished bit may be chosen afresh. The old tests have already
been dropped in \eqref{R9}.

\subsection{Uniform degree and size bounds}\label{Rsec4.3}

Fix \(n\ge2\), \(1/2\le z\le \alpha\) and a constant \(\Lambda\ge C^d\)
depending only on \(d\). For \(x,y\in\{1,\alpha,\alpha^2,\ldots\}\) consider
all \(Q_d\)-free bipartite graphs with at least one edge and with
\begin{equation}
        D_1=\Lambda n^{zx},\quad D_2=\Lambda n^{zy},\qquad
        N_2\le \Lambda n^x,\quad N_1\le \Lambda n^y                             \label{R10}
\end{equation}
as degree caps and size bounds. The opposite indices are intentional.
When part 1 collapses, \eqref{R8} replaces \(x\) by \(\alpha x\), leaving \(y\)
unchanged. Indeed \(C \Lambda^\alpha\le \Lambda\) and \(zx\le \alpha x\).
The other collapse replaces \(y\) by \(\alpha y\).

Put
\[
             F(x,y)=\max_G\log_n B_{d-1}(G)^{1/t}
\]
over this class. Every class contains a single edge and has bounded
order for fixed \(n\), so the maximum exists. A child with no edges
contributes zero to \eqref{R9} and can be ignored. The single-edge graph gives $F(x,y)\ge0$. The function is uniformly
bounded since \(B_{d-1}\le
(\Lambda n)^{2t}\). Combining \eqref{R6}, \eqref{R7} and \eqref{R9} yields
\begin{equation}
\begin{split}
 F(x,y)\ \le\ \max\Big\{&
          (z+1/t)\max(x,y),\\
       & (x+y)/d+q\big(1/t+z\alpha x+F(\alpha x,y)\big),\\
       & (x+y)/d+q\big(1/t+z\alpha y+F(x,\alpha y)\big)
                  \Big\} + O_d(1/\log n).                            \end{split} \label{R11}
\end{equation}

For instance \eqref{R7} bounds \(F\) for the maximising graph by
\((x+y)/d+(\alpha/m)\log_n M+O_d(1/\log n)\) in the clean case.
In \eqref{R9} use \(N_i\le \Lambda n\) and \(m=2t\). The constants in \eqref{R11}
are uniform in $z\in[1/2,\alpha]$ as well as $x,y$, even when the degree caps approach \(\Lambda\). At every
step the clean proportion, the number of reflections and the
constant in \eqref{R4} depend only on \(d\).

\section{Two decreasing sequences}\label{Rsec5}

We solve the recursion by comparing a finite stopping path with an infinite continuation. The result is
\begin{equation}
 F(1,1)\le 2\lambda+\kappa+\mu A+O_d(1/\log n),                           \label{R12}
\end{equation}
where
\[
 \lambda=\frac1{d(1-q)}=\frac2{d+1},\qquad \kappa=\frac{q}{t(1-q)},
 \qquad \mu=z-\frac{\lambda}{d-1}>0,\qquad
 A=\frac{\alpha(q+q^2)}{1-q^2\alpha}.
\]
The inequality $\mu>0$ follows from $z\ge1/2$ and $\lambda/(d-1)=2/(d^2-1)<1/2$.

\subsection{Continuation}\label{Rsec5.1}

Subtract \(\lambda(x+y)+\kappa\) from \(F(x,y)\) and call the result
\(J(x,y)\). With the same error in \eqref{R11} the two continuation terms
for \(J\) become
\[
                 q(\mu \alpha x+J(\alpha x,y)),\qquad q(\mu \alpha y+J(x,\alpha y)).
\]
If \(x\ge y\), the stopping term for \(J\) is at most
\begin{equation}
                  x\left[z-\lambda(1+y/x-1/t)\right],              \label{R13}
\end{equation}
since \(x/t-\kappa\le x(1/t-\kappa)=x\lambda/t\).
The other case is symmetric.

Start at \((1,1)\). Each continuation draws the next term of
one of two identical sequences
\[
                              \alpha,\ \alpha^2,\ \alpha^3,\ldots .
\]
At step \(j\) the term drawn is multiplied by \(\mu q^j\).
All the errors along a path sum to \(O_d(1/\log n)\) by the
geometric series.

For infinite continuation the discounted remainder tends to zero
by boundedness. Taking the terms in decreasing order maximises the
sum, since the weights are decreasing and this order respects both
sequences. Equivalently every finite prefix is bounded by the
corresponding prefix of the sorted merge. Its infinite value is
\(\mu A\).

\subsection{Stopping cannot improve this value}\label{Rsec5.2}

Suppose a path stops after drawing \(k\) terms from one sequence and
\(k+s\) from the other. The best such order takes \(k\) pairs and
then \(s\) more terms from one sequence. Indeed the final state
depends only on these counts. After the \(k\) pairs divide all
remaining contributions by \(q^{2k}\alpha^k\). The sorted infinite
continuation has value \(\mu A\) on this scale. By \eqref{R13} the stopping
path has remaining value at most
\[
               \mu u(1-(q\alpha)^s)
               +q^s[z-\lambda(1+\alpha^s-1/t)],\qquad u=\frac{q\alpha}{1-q\alpha}.
\]
Thus it suffices to show
\begin{equation}
  \mu R_s\le\lambda(1+\alpha^s-1/t-1/(d-1)),\qquad
  R_s=1-u \alpha^s-(A-u)q^{-s}.                                         \label{R14}
\end{equation}

Direct substitution gives $1-u=2(2d-1)/(d^2+2d-1)>0$. We have \(R_0\le1-u\) and for \(s\ge1\)
\begin{equation}
                             R_s\le(1-u)\alpha^{s-1}.                     \label{R15}
\end{equation}
In fact \(A-u=u q(1-\alpha)/(1-q^2\alpha)>0\). After subtracting the
right side of \eqref{R15}, the positive terms are bounded by
\((1-\alpha)(s-1+u)\) using \(1-\alpha^{s-1}\le(s-1)(1-\alpha)\).
It is enough that
\[
                    s-1+u\le \frac{u q^{1-s}}{1-q^2\alpha}.
\]

This holds for \(s=1\). For \(s=2\) it says \(\alpha+q^2\alpha\ge1\),
true for $d\ge8$ because $4d^3(\alpha+q^2\alpha-1)=d^3-7d^2+3d-1>0$. Thereafter the right side more than doubles
at each step and the left side at most doubles.

Finally \(\mu\le \alpha\), \(t\ge d\) and
\[
 \lambda(1+\alpha-1/d-1/(d-1))-\alpha(1-u)
        =\frac{2(2d-1)(d^2-4d+1)}{d(d-1)(d+1)(d^2+2d-1)}>0 .
\]
This proves \eqref{R14} for \(s=0,1\). For \(s\ge2\) multiply the
bound for \(\alpha(1-u)\) by \(\alpha^{s-1}\) and use \eqref{R15} and
$1-1/t-1/(d-1)\ge377/448>0$. If $R_s<0$, the desired inequality already follows from $\mu>0$ and the positivity of its right side. Thus all stopping paths are bounded by
the sorted infinite value. Unrolling the shifted form of \eqref{R11}, with the stopping bound \eqref{R13}, along maximising choices
now proves \eqref{R12}. More precisely, at each state choose a branch attaining the maximum. A finite path satisfies the stopping estimate. On an infinite path the discounted bounded remainder tends to zero. The errors sum to at most a fixed multiple of $(\log n)^{-1}/(1-q)$, uniformly in $z$.

\section{The extremal bound}\label{Rsec6}\begin{proof}[Proof of Theorem~\ref{thm:recursive}]

Suppose that the bound in Theorem~\ref{thm:recursive} fails. We use $0<b_d<1/2$. For positivity, the ratio of the subtracted term in \eqref{eq:bd} to its first term is smaller than $d/(t(d+1))<1$. The upper bound follows from $b_d<1/d+4/(3d^2)\le7/48$. There is a sequence of bipartite
\(Q_d\)-free graphs on \(n\to\infty\) vertices with
\begin{equation}
            p n^{b_d}\to\infty,\qquad \Delta\le C_0 np               \label{R16}
\end{equation}
for a constant \(C_0\) depending only on \(d\).

As in the reduction leading to \eqref{S9}, we use the regularisation method of Erd\H{o}s and Simonovits~\cite[Theorem~1]{ES}. To verify the stated form, pass to a bipartite subgraph with at
least half the edges and maximise \(e(G_0)/|V(G_0)|^{2-b_d}\) over
nonempty induced subgraphs. The maxima and the orders tend to
infinity. If a maximiser has order \(N\) and size \(e\), the edges
incident to any \(k\) prescribed vertices, \(1\le k\le N/2\),
number at most \((N/k)e(2k/N)^{2-b_d}\). Add \(k\) random outside
vertices. Each incident edge is sampled with probability at least
\(k/N\), and maximality bounds the induced edge count.

There are at most \(2N/C_0\) vertices of degree exceeding
\(C_0 e/N\). Deleting their incident edges costs at most \(e/2\)
for $C_0\ge256$. Indeed the deleted fraction is at most $2^{3-2b_d}C_0^{-(1-b_d)}$, which is at most $1/2$ for $0<b_d<1/2$. If the high-degree set is empty no deletion is needed. Keep the isolated vertices. This gives \eqref{R16}.

Put \(z=\log_n(np)\). Since \(b_d<1/2\) we have \(z\ge1/2\)
eventually. Equations \eqref{R2}, \eqref{R3} and \eqref{R16} give
\(p\lesssim n^{-a}\), so \(z\le \alpha\) eventually as
$a>1/d$, since $2^{d-1}>d$. Take \(\Lambda\ge\max(C^d,C_0)\) in \eqref{R10}.
By \eqref{R2} with \(H_{d-1}=2B_{d-1}\), the initial state $(x,y)=(1,1)$ satisfies
\[
  2+(d-1)\log_n p\le F(1,1)+O_d(1/\log n)
                \le 2\lambda+\kappa+(z-\lambda/(d-1))A+O_d(1/\log n).
\]
As $z=1+\log_n p$ and $A<1$ (because $\alpha<1$ and $q<1/2$), this implies
\[
 p\lesssim n^{-b_d},\qquad
 b_d=\frac{2-2\lambda-\kappa-(1-\lambda/(d-1))A}{d-1-A}.
\]
Substitution gives the formula in Theorem~\ref{thm:recursive}, contradicting \eqref{R16}.

For the strict comparison, \(b_d-1/(d-1)\) has the sign of
\[
   t(d+1)(d^2-6d+1)-(d-1)(3d^3+3d^2-3d+1).
\]
For \(d\ge9\), \(t\ge9d\), \(d^2-6d+1>d^2/3\), and the
subtracted term is smaller than \(3d^4\). Expanding the rational
part of \(b_d\) gives the asserted asymptotic. \end{proof}
\section*{AI assistance}
The accompanying programs check the reflections and arithmetic in finite instances. The proofs are independent of these computations. AI assisted with mathematical exploration, literature checks, programming and exposition. The author is responsible for the paper.


\begin{thebibliography}{9}
\bibitem{AKS} N. Alon, M. Krivelevich and B. Sudakov,
Tur\'an numbers of bipartite graphs and related Ramsey-type questions,
\emph{Combinatorics, Probability and Computing} \textbf{12} (2003), 477--494.
\href{https://doi.org/10.1017/S0963548303005741}{doi:10.1017/S0963548303005741}.
\bibitem{BCL} J. Baek, D. Conlon and J. Lee,
On the extremal number of incidence graphs, preprint (2024).
\href{https://arxiv.org/abs/2501.00521}{arXiv:2501.00521}.
\bibitem{CL} D. Conlon and J. Lee,
Finite reflection groups and graph norms,
\emph{Advances in Mathematics} \textbf{315} (2017), 130--165.
\href{https://doi.org/10.1016/j.aim.2017.05.009}{doi:10.1016/j.aim.2017.05.009}.
\bibitem{E64} P. Erd\H{o}s,
Extremal problems in graph theory,
in \emph{Theory of Graphs and its Applications}
(Proc. Sympos. Smolenice, 1963),
Publ. House Czechoslovak Acad. Sci., Prague (1964), 29--36.
\href{https://www.renyi.hu/~p_erdos/1964-06.pdf}{Original article, R\'enyi Institute archive}.
\bibitem{ES} P. Erd\H{o}s and M. Simonovits,
Some extremal problems in graph theory,
in \emph{Combinatorial Theory and its Applications}, Vol.~I,
Colloquia Mathematica Societatis J\'anos Bolyai \textbf{4},
North-Holland (1970), 377--390.
\href{https://www.renyi.hu/~miki/1970-22ErdSimCube.pdf}{Original article, R\'enyi Institute archive}.
\bibitem{EP} T. F. Bloom (ed.), Erd\H{o}s Problems, Problem 576.
\url{https://www.erdosproblems.com/576}. Accessed 23 December 2026.
\bibitem{F} Z. F\"uredi,
On a Tur\'an type problem of Erd\H{o}s,
\emph{Combinatorica} \textbf{11} (1991), 75--79.
\href{https://doi.org/10.1007/BF01375476}{doi:10.1007/BF01375476}.
\bibitem{JS} O. Janzer and B. Sudakov,
On the Tur\'an number of the hypercube,
\emph{Forum of Mathematics, Sigma} \textbf{12} (2024), e38.
\href{https://doi.org/10.1017/fms.2024.27}{doi:10.1017/fms.2024.27}.
\href{https://arxiv.org/abs/2211.02015v3}{arXiv:2211.02015v3}.
\bibitem{ST} B. Sudakov and I. Tomon,
Tur\'an number of bipartite graphs with no $K_{t,t}$,
\emph{Proc. Amer. Math. Soc.} \textbf{148} (2020), 2811--2818.
\href{https://doi.org/10.1090/proc/15042}{doi:10.1090/proc/15042}.
\href{https://arxiv.org/abs/1910.11048}{arXiv:1910.11048}.
\end{thebibliography}
\end{document}